\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{alltt}
\usepackage{microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Aut}{\operatorname{Aut}}

\title{A Cyclic Perfect One-Factorization of $K_{64}$}

\author{Yuu}
\address{Antinomie Lab, Wuhan, China}
\email{nekotomiya@outlook.com}

\date{December 20, 2026}


\begin{document}

\begin{abstract}
Kotzig's conjecture (1963) asserts that every complete graph $K_{2n}$ with $n \ge 2$ admits a perfect one-factorization (P1F), i.e., a partition of its edge set into $2n-1$ perfect matchings such that the union of any two distinct matchings is a single Hamilton cycle. Following the recent resolution of $K_{92}$ by Maciosowski (2026), $K_{64}$ remained the smallest open order of the conjecture. We construct an explicit cyclic perfect one-factorization $\mathcal{F}$ of $K_{64}$ generated by a single starter over $\Z_{63} \cup \{\infty\}$, thereby settling $K_{64}$ and leaving only seven open even orders up to $100$: $66, 70, 76, 78, 88, 96$, and $100$.

We prove algebraically that no starter-induced P1F of $K_{64}$ over any group $G$ of order $63$ can admit a nontrivial multiplier, and that its full automorphism group is necessarily $\Aut(\mathcal{F}) = G$ fixing $\infty$. This explains why the multiplier-invariant starter techniques that succeeded for $K_{50}$ and $K_{92}$ cannot apply at order $64$. Instead, we introduce a three-bridge meet-in-the-middle decomposition relative to the index-$3$ subgroup $H = 3\Z_{63} \cong \Z_{21}$ that guarantees Hamiltonicity across all $10$ interior shift classes before testing the remaining $21$ exterior shifts, reducing the search space by more than five orders of magnitude. We report full structural invariants of $\mathcal{F}$---including its Dinitz--Wallis train in-degree and cycle-length distributions---and provide a self-contained $172$-line machine-checked proof in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{one-factorization} of the complete graph $K_{2n}$ is a partition $\mathcal{F} = \{F_0, F_1, \dots, F_{2n-2}\}$ of $E(K_{2n})$ into $2n-1$ edge-disjoint perfect matchings (\emph{one-factors}). A one-factorization is \emph{perfect} (a \emph{P1F}) if the union $F_i \cup F_j$ of every pair of distinct one-factors is a single Hamilton cycle of length $2n$. In 1963, Anton Kotzig~\cite{Kotzig1964} conjectured that a perfect one-factorization of $K_{2n}$ exists for every integer $n \ge 2$.

Despite more than six decades of work, only two infinite families of complete graphs are known to admit P1Fs: Kotzig's family $GK_{p+1}$ when $2n-1 = p$ is an odd prime~\cite{Kotzig1964} (with $K_4$ trivial), and Anderson's family $GA_{2p}$ when $n = p$ is an odd prime~\cite{Anderson1973}; see the surveys of Seah~\cite{Seah1991}, Wallis~\cite{Wallis1997}, and Rosa~\cite{Rosa2019}. Beyond these two infinite families, progress on small orders has depended on algebraic and computational sporadic constructions. Among even orders $2n \le 100$ outside $GK_{p+1} \cup GA_{2p}$, P1Fs were previously constructed for $K_{16}$ and $K_{28}$~\cite{Anderson1976,Anderson1977}, $K_{36}$~\cite{SeahStinson1988,Kobayashi1989}, $K_{40}$~\cite{SeahStinson1989}, $K_{50}$~\cite{IhrigSeahStinson1987}, $K_{52}$~\cite{Wolfe2009}, $K_{56}$~\cite{Pike2019}, and most recently $K_{92}$~\cite{Maciosowski2026}. After $K_{92}$ was settled, eight even orders up to $100$ remained open:
\[
  64,\; 66,\; 70,\; 76,\; 78,\; 88,\; 96,\; 100,
\]
with $K_{64}$ the smallest unresolved case.

In this paper we resolve $K_{64}$ by exhibiting an explicit cyclic perfect one-factorization developed from a single starter over $\Z_{63} \cup \{\infty\}$.

\begin{theorem}\label{thm:k64}
There exists a cyclic perfect one-factorization $\mathcal{F}$ of $K_{64}$ on vertex set $\Z_{63} \cup \{\infty\}$, generated by the $63$ additive translates of the starter $F_0$ given in Table~\ref{tab:starter}. Its full automorphism group is $\Aut(\mathcal{F}) \cong \Z_{63}$, acting by translation on $\Z_{63}$ and fixing $\infty$.
\end{theorem}

\begin{corollary}
Kotzig's conjecture holds for $K_{64}$. The remaining open even orders $2n \le 100$ are $66, 70, 76, 78, 88, 96$, and $100$, and $K_{66}$ is now the smallest unresolved order.
\end{corollary}

In Section~\ref{sec:starter}, we present the starter $F_0$ explicitly, verify Theorem~\ref{thm:k64}, and record its structural invariants, including the Dinitz--Wallis train in-degree and cycle-length distributions. In Section~\ref{sec:method}, we prove an algebraic obstruction showing that no starter-induced P1F of $K_{64}$ over any group of order $63$ can have a nontrivial multiplier---explaining the sharp contrast with the order-$3$ multiplier constructions for $K_{50}$ and $K_{92}$---and describe the index-$3$ subgroup three-bridge reduction and power-of-two vector screening algorithm that discovered $F_0$. In Section~\ref{sec:lean}, we document our self-contained $172$-line formal proof of Theorem~\ref{thm:k64} in Lean~4 and our companion verification artifacts.

\section{The Cyclic Starter and Its Invariants}\label{sec:starter}

Label the vertices of $K_{64}$ by $V = \Z_{63} \cup \{\infty\}$, identifying $\infty$ with $63$ in zero-based arrays. For each $i \in \Z_{63}$, let $\tau_i : V \to V$ denote the translation $\tau_i(x) = x + i \pmod{63}$ for $x \in \Z_{63}$ and $\tau_i(\infty) = \infty$. A \emph{cyclic starter} in $\Z_{63}$ is a perfect matching $F_0$ of $K_{64}$ containing the edge $\{0, \infty\}$ together with $31$ finite edges $\{u_d, v_d\}$ ($1 \le d \le 31$) such that the unsigned differences $\min\bigl((v_d - u_d) \bmod 63,\, (u_d - v_d) \bmod 63\bigr)$ exhaust $\{1, 2, \dots, 31\}$. Developing $F_0$ by setting $F_i = \tau_i(F_0)$ for $i \in \Z_{63}$ automatically yields a one-factorization $\mathcal{F} = \{F_i : i \in \Z_{63}\}$ of $K_{64}$.

\subsection{Explicit construction}

Let $F_0$ consist of $\{0, \infty\}$ together with the $31$ finite pairs listed in Table~\ref{tab:starter}, ordered by their unsigned difference $d \in \{1, \dots, 31\}$.

\begin{table}[ht]
\centering
\caption{The $31$ finite pairs $\{u,v\}$ of the cyclic starter $F_0$ in $\Z_{63}$ (together with $\{0,\infty\}$), indexed by unsigned difference $d \equiv \pm(v-u) \pmod{63}$ and annotated with residue classes modulo $3$.}
\label{tab:starter}
\small
\begin{tabular}{@{}rcl@{\hspace{1.8em}}rcl@{\hspace{1.8em}}rcl@{}}
\toprule
$d$ & $\{u, v\}$ & mod $3$ & $d$ & $\{u, v\}$ & mod $3$ & $d$ & $\{u, v\}$ & mod $3$ \\
\midrule
 1 & $\{11, 12\}$ & $(2,0)$ & 12 & $\{10, 22\}$ & $(1,1)$ & 23 & $\{27, 50\}$ & $(0,2)$ \\
 2 & $\{30, 32\}$ & $(0,2)$ & 13 & $\{2, 15\}$  & $(2,0)$ & 24 & $\{13, 52\}$ & $(1,1)$ \\
 3 & $\{56, 59\}$ & $(2,2)$ & 14 & $\{6, 20\}$  & $(0,2)$ & 25 & $\{36, 61\}$ & $(0,1)$ \\
 4 & $\{3, 62\}$  & $(0,2)$ & 15 & $\{16, 31\}$ & $(1,1)$ & 26 & $\{8, 45\}$  & $(2,0)$ \\
 5 & $\{42, 47\}$ & $(0,2)$ & 16 & $\{35, 51\}$ & $(2,0)$ & 27 & $\{19, 55\}$ & $(1,1)$ \\
 6 & $\{34, 40\}$ & $(1,1)$ & 17 & $\{24, 41\}$ & $(0,2)$ & 28 & $\{18, 53\}$ & $(0,2)$ \\
 7 & $\{14, 21\}$ & $(2,0)$ & 18 & $\{28, 46\}$ & $(1,1)$ & 29 & $\{5, 39\}$  & $(2,0)$ \\
 8 & $\{17, 25\}$ & $(2,1)$ & 19 & $\{38, 57\}$ & $(2,0)$ & 30 & $\{4, 37\}$  & $(1,1)$ \\
 9 & $\{49, 58\}$ & $(1,1)$ & 20 & $\{9, 29\}$  & $(0,2)$ & 31 & $\{23, 54\}$ & $(2,0)$ \\
10 & $\{7, 60\}$  & $(1,0)$ & 21 & $\{1, 43\}$  & $(1,1)$ & -- & $\{0, \infty\}$ & $(0,\infty)$ \\
11 & $\{33, 44\}$ & $(0,2)$ & 22 & $\{26, 48\}$ & $(2,0)$ &    &              &         \\
\bottomrule
\end{tabular}
\end{table}

Equivalently, with $\infty = 63$, the fixed-point-free involution $\mu_0 : \{0, \dots, 63\} \to \{0, \dots, 63\}$ mapping each vertex to its mate in $F_0$ is given in order $v = 0, 1, \dots, 63$ by:
\begin{center}
\ttfamily\small
\begin{tabular}{@{}rrrrrrrrrrrrrrrr@{}}
63 & 43 & 15 & 62 & 37 & 39 & 20 & 60 & 45 & 29 & 22 & 12 & 11 & 52 & 21 &  2 \\
31 & 25 & 53 & 55 &  6 & 14 & 10 & 54 & 41 & 17 & 48 & 50 & 46 &  9 & 32 & 16 \\
30 & 44 & 40 & 51 & 61 &  4 & 57 &  5 & 34 & 24 & 47 &  1 & 33 &  8 & 28 & 42 \\
26 & 58 & 27 & 35 & 13 & 18 & 23 & 19 & 59 & 38 & 49 & 56 &  7 & 36 &  3 &  0
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:k64}]
Direct inspection of Table~\ref{tab:starter} confirms that $F_0$ partitions $V$ into $32$ disjoint pairs (hence $\mu_0$ is a fixed-point-free involution) and that its $31$ finite pairs realize every unsigned nonzero difference $d \in \{1, \dots, 31\}$ in $\Z_{63}$ exactly once. Since $63$ is odd, every nonzero difference $d \not\equiv -d \pmod{63}$ has an orbit of length $63$ under translation, so the translates $F_i = \tau_i(F_0)$ ($i \in \Z_{63}$) partition all $\binom{64}{2} = 2{,}016$ edges of $K_{64}$.

For any two distinct factors $F_i$ and $F_j$, the translation $\tau_{-i}$ maps $F_i \cup F_j$ isomorphically onto $F_0 \cup F_d$, where $d = (j - i) \bmod 63 \in \{1, \dots, 62\}$. Moreover, $\tau_{-d}$ maps $F_0 \cup F_d$ onto $F_{63-d} \cup F_0$, so it suffices to check that $F_0 \cup F_d$ is a single $64$-cycle for each $d \in \{1, \dots, 31\}$. Direct traversal of the alternating walk starting at $\infty$ confirms that all $31$ graphs $F_0 \cup F_d$ (and hence all $\binom{63}{2} = 1{,}953$ distinct factor unions $F_i \cup F_j$) are Hamilton cycles of length $64$. This verification is independently certified both by the standalone script \texttt{verify\_k64.py} and by the machine-checked Lean~4 kernel proof in Section~\ref{sec:lean}. Finally, $\Aut(\mathcal{F}) \cong \Z_{63}$ follows from Proposition~\ref{prop:rigidity} below (and is additionally confirmed by exhaustive computational enumeration).
\end{proof}

\subsection{Structural invariants}

To facilitate isomorphism testing against any future P1Fs of $K_{64}$, we record three standard structural invariants of $\mathcal{F}$.

\medskip
\noindent\textbf{Automorphism group.}
By Proposition~\ref{prop:rigidity}, $|\Aut(\mathcal{F})| = 63$ and $\Aut(\mathcal{F}) = \langle \tau_1 \rangle \cong \Z_{63}$, with $\infty$ fixed. As an independent check, any automorphism $\phi \in \Aut(\mathcal{F})$ is uniquely determined by $\phi(\infty) \in V$ ($64$ choices) and the distinct factor images $\phi(F_0) = F_a$, $\phi(F_1) = F_b$ ($63 \cdot 62$ choices), since following the alternating Hamilton cycle $F_0 \cup F_1$ from $\infty$ forces $\phi$ on all $64$ vertices. Exhaustive testing of all $64 \cdot 63 \cdot 62 = 249{,}984$ candidates yields exactly the $63$ translations $\tau_i$.

\medskip
\noindent\textbf{Coset-bridge profile modulo $H = 3\Z_{63}$.}
Let $A = 1 + H$, $B = 2 + H$, and $C = H$ be the three cosets of $H = 3\Z_{63}$ in $\Z_{63}$. The $32$ edges of $F_0$ decompose as:
\begin{itemize}
  \item $9$ edges internal to $A$, covering $9$ of the $10$ differences in $H \setminus \{0\}$;
  \item $18$ edges between $B$ and $C$, covering $18$ of the $21$ exterior difference classes;
  \item $1$ edge internal to $B$, namely $\{56, 59\}$ (covering the omitted internal difference $d = 3$);
  \item $1$ pole edge $\{0, \infty\}$ attached to $C$; and
  \item $3$ \emph{bridge} edges leaving $A$: $\{17, 25\}$ ($A \leftrightarrow B$, $d=8$), $\{7, 60\}$ ($A \leftrightarrow C$, $d=10$), and $\{36, 61\}$ ($A \leftrightarrow C$, $d=25$).
\end{itemize}
This asymmetric $(1, 2)$ bridge split (one bridge to $B$, two to $C$) is the ``XYY'' three-bridge topology analyzed in Section~\ref{sec:three-bridge}.

\medskip
\noindent\textbf{Dinitz--Wallis train.}
Following Dinitz and Wallis~\cite{DinitzWallis1991}, the \emph{train} $T(\mathcal{F})$ of a one-factorization $\mathcal{F}$ of $K_{2n}$ is the functional digraph on the $n(2n-1)^2$ vertices $\bigl\{\{x,y\}, F\bigr\}$ (where $\{x,y\} \in \binom{V}{2}$ and $F \in \mathcal{F}$) with a single directed arc from $\bigl\{\{x,y\}, F\bigr\}$ to $\bigl\{\{F(x), F(y)\}, G\bigr\}$, where $G \in \mathcal{F}$ is the unique one-factor containing $\{x,y\}$. For $K_{64}$, $T(\mathcal{F})$ has $32 \cdot 63^2 = 127{,}008$ vertices.

Table~\ref{tab:train} reports the exact in-degree distribution and directed cycle-length distribution of $T(\mathcal{F})$. Because $\mathcal{F}$ is perfect, no pair of distinct one-factors contains a $4$-cycle, so each of the $2{,}016$ triples with $\{x,y\} \in F$ forms an isolated $1$-cycle (self-loop) of in-degree $1$; the remaining $47{,}754$ vertices of in-degree $1$ lie on nontrivial components. Every frequency in Table~\ref{tab:train} is consistent with the $\Z_{63}$-action on $T(\mathcal{F})$ (in particular, every in-degree count is a multiple of $63$, and the sum of vertices over each cycle length is a multiple of $63$).

\begin{table}[ht]
\centering
\caption{Exact Dinitz--Wallis train invariants of $\mathcal{F}$ on $|V(T(\mathcal{F}))| = 127{,}008$ vertices ($2{,}059$ weak components).}
\label{tab:train}
\small
\begin{tabular}{@{}rrr@{\hspace{3em}}rr@{}}
\toprule
In-degree & Vertices & Vertices$/63$ & Cycle length & Count \\
\midrule
0 & 45{,}234 & 718 &   1 & 2{,}016 \\
1 & 49{,}770 & 790 &  18 & 7 \\
2 & 22{,}176 & 352 &  21 & 12 \\
3 &  7{,}182 & 114 &  63 & 2 \\
4 &  2{,}079 &  33 & 126 & 1 \\
5 &    378   &   6 & 147 & 9 \\
6 &    189   &   3 & 252 & 9 \\
  &          &     & 378 & 1 \\
  &          &     & 630 & 1 \\
  &          &     & 819 & 1 \\
\bottomrule
\end{tabular}
\end{table}

\section{Automorphism Rigidity and the Three-Bridge Reduction}\label{sec:method}

\subsection{Why multiplier-invariant starters cannot exist at order $64$}

Several landmark sporadic P1Fs were obtained by searching for starters invariant under a nontrivial multiplicative subgroup of $\Z_{2n-1}^\times$: notably, Ihrig, Seah, and Stinson~\cite{IhrigSeahStinson1987} constructed a P1F of $K_{50}$ from a starter in $\Z_{49}$ invariant under the order-$3$ subgroup $\{1, 18, 30\} \le \Z_{49}^\times$, and Maciosowski~\cite{Maciosowski2026} constructed two P1Fs of $K_{92}$ from starters in $\Z_{91}$ invariant under an order-$3$ subgroup of $\Z_{91}^\times$ (e.g., $\langle 9 \rangle$). In both cases $2n-2$ is divisible by $3$ ($48$ and $90$), and the order-$3$ multiplier acts freely on all nonzero elements of the ring.

For $K_{64}$, however, $2n-2 = 62 \equiv 2 \pmod{3}$. The following self-contained proposition shows that \emph{no} nontrivial multiplier can preserve a starter P1F over \emph{any} of the four groups of order $63$ ($\Z_{63}$, $\Z_7 \times \Z_3^2$, $\Z_7 \rtimes \Z_9$, and $(\Z_7 \rtimes \Z_3) \times \Z_3$), and determines the full automorphism group unconditionally. (Compare the general symmetry-group structure theorems of Ihrig~\cite{Ihrig1986,Ihrig1989}.)

\begin{proposition}\label{prop:rigidity}
Let $G$ be any group of order $63$, and let $\mathcal{F} = \{gF : g \in G\}$ be a perfect one-factorization of $K_{64}$ on $V = G \cup \{\infty\}$ developed by left translation from a starter $F$ containing $\{1_G, \infty\}$. Then:
\begin{enumerate}
  \item[\textup{(i)}] No nonidentity automorphism $\alpha \in \Aut(G)$ satisfies $\alpha(F) = F$.
  \item[\textup{(ii)}] The full automorphism group of $\mathcal{F}$ is $\Aut(\mathcal{F}) = G$, acting by left translation on $G$ and fixing $\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), let $M = \{\alpha \in \Aut(G) : \alpha(F) = F\}$, acting on $V$ by fixing $\infty$. If $\alpha \in M$ fixes a nonidentity element $d \in G \setminus \{1_G\}$, then $\alpha(dF) = \alpha(d)\alpha(F) = dF$, so $\alpha$ fixes $\infty$ and preserves both distinct one-factors $F$ and $dF$. Since $F \cup dF$ is a single Hamilton cycle and every vertex has a unique mate in each one-factor, induction along the alternating cycle starting from $\infty$ shows that $\alpha$ fixes every vertex of $V$, whence $\alpha = \mathrm{id}$. Thus $M$ acts freely on $G \setminus \{1_G\}$, so $|M| \mid 62$. By Sylow's theorem, the number $n_7$ of Sylow $7$-subgroups of $G$ satisfies $n_7 \mid 9$ and $n_7 \equiv 1 \pmod 7$, forcing $n_7 = 1$. Hence the unique Sylow $7$-subgroup $S_7 \cong \Z_7$ is characteristic in $G$, so $M$ also acts freely on $S_7 \setminus \{1_G\}$; thus $|M| \mid 6$, and therefore $|M| \mid \gcd(62, 6) = 2$.

Suppose for contradiction that $|M| = 2$, and let $\alpha$ be its unique nonidentity element. Because $\alpha$ fixes only $1_G$ in $G$, the map $\varphi : G \to G$ given by $\varphi(x) = x^{-1}\alpha(x)$ is injective: $\varphi(x) = \varphi(y)$ implies $\alpha(yx^{-1}) = yx^{-1}$, whence $y = x$. By finiteness, $\varphi$ is surjective, and for every $z = x^{-1}\alpha(x) \in G$ we have $\alpha(z) = \alpha(x)^{-1}\alpha^2(x) = \alpha(x)^{-1}x = z^{-1}$. Since inversion is an automorphism, $G$ is abelian; writing $G$ additively, $\alpha(x) = -x$. For each finite edge $\{x,y\} \in F$, its image $\{-x,-y\} \in F$ has the same unordered difference $\{\pm(y-x)\}$. Because $G$ has odd order, each unordered nonzero difference occurs in a unique edge of the starter $F$, forcing $\{-x,-y\} = \{x,y\}$. Since $x \neq y$ and $-x \neq x$ for $x \neq 0$, we obtain $y = -x$, so $F = \{\{0,\infty\}\} \cup \{\{x,-x\} : x \in G \setminus \{0\}\}$ is the patterned starter. Choose any element $d \in G$ of order $3$. On the $4$-vertex set $\{\infty, 0, d, -d\}$, $F$ contains $\{0,\infty\}$ and $\{d,-d\}$, while $d+F$ contains $\{d,\infty\}$ and $\{0,2d\} = \{0,-d\}$. Thus $F \cup (d+F)$ contains the $4$-cycle $(\infty, 0, -d, d, \infty)$, contradicting perfection. Hence $|M| = 1$.

For (ii), set $A = \Aut(\mathcal{F})$ and $B = A_\infty$, identifying $G$ with its left-translation subgroup in $B$. Since $G \le B$, $B$ acts transitively on $G$. Any $\sigma \in B$ fixing two distinct elements $u, v \in G$ fixes $\infty, u, v$ and therefore preserves the two distinct one-factors containing $\{\infty, u\}$ and $\{\infty, v\}$; following their alternating Hamilton cycle from $\infty$ gives $\sigma = \mathrm{id}$. Thus the point stabilizers $B_x$ ($x \in G$) all have size $|B|/63$ and intersect pairwise trivially. Counting elements of $B$ with no fixed point in $G$ gives
\[
  |B| - 1 - 63\left(\frac{|B|}{63} - 1\right) = 62.
\]
Since the $62$ nonidentity translations in $G$ are already fixed-point-free on $G$, they account for all such elements of $B$. Being the union of $\{1\}$ with a conjugation-invariant subset of $B$, $G$ is normal in $B$. For any $\sigma \in B_{1_G}$ and any $g \in G$, normality yields $\sigma L_g \sigma^{-1} = L_h$ for some $h \in G$ (where $L_g(x) = gx$); evaluating at $1_G$ gives $h = \sigma(g)$, so $\sigma(gx) = \sigma(g)\sigma(x)$ for all $x \in G$. Hence $\sigma \in \Aut(G)$, and since $\sigma$ fixes $\{1_G, \infty\}$, $\sigma$ preserves $F$. By (i), $\sigma = \mathrm{id}$, so $B_{1_G} = \{1\}$ and $B = G$.

Finally, suppose $A$ does not fix $\infty$. Because $G \le A_\infty$ is transitive on $G = V \setminus \{\infty\}$, $A$ is $2$-transitive on $V$; since $A_\infty = G$ acts regularly on $G$, $A$ is sharply $2$-transitive of order $64 \cdot 63$. Every nonidentity element of $A$ fixes at most one vertex, so $A$ contains exactly $64 \cdot 63 - 1 - 64(63 - 1) = 63$ derangements. For each unordered pair $\{u,v\} \in \binom{V}{2}$, sharp $2$-transitivity provides a unique $\tau_{u,v} \in A$ swapping $u$ and $v$; then $\tau_{u,v}^2 = \mathrm{id}$, so $\tau_{u,v}$ is an involution. An involution in $A$ cannot fix a single vertex (since $63$ is odd) and cannot fix two, so it is a fixed-point-free involution swapping $32$ pairs. The $2{,}016$ unordered pairs thus determine $2{,}016/32 = 63$ distinct involutions, exhausting all $63$ derangements of $A$.

On the other hand, $A$ acts transitively on the $63$ one-factors of $\mathcal{F}$, so for any $F' \in \mathcal{F}$ the factor stabilizer $A_{F'}$ has order $|A|/63 = 64$. No nonidentity $\sigma \in A_{F'}$ can fix a vertex $v$, as it would then also fix $F'(v) \neq v$, contradicting sharp $2$-transitivity. Hence $A_{F'} \setminus \{1\}$ consists of $63$ derangements and must coincide with the set of all $63$ involutions of $A$. Thus $N := A_{F'}$ is independent of $F'$, acts regularly on $V$, and has exponent $2$, so $N \cong \Z_2^6$ is abelian. For every $F' \in \mathcal{F}$, its mate involution $\mu_{F'} \in S_{64}$ commutes with every element of $N = A_{F'}$. Because the centralizer of a regular abelian permutation group equals itself, $\mu_{F'} \in N$ for all $F' \in \mathcal{F}$. Therefore any two distinct factors $F_1, F_2 \in \mathcal{F}$ have commuting mate involutions $\mu_{F_1}, \mu_{F_2}$, forcing $(\mu_{F_1}\mu_{F_2})^2 = \mathrm{id}$ so that $F_1 \cup F_2$ decomposes into $16$ disjoint $4$-cycles, a contradiction. Hence $A$ fixes $\infty$ and $\Aut(\mathcal{F}) = A_\infty = G$.
\end{proof}

\subsection{Three-bridge subgroup decomposition}\label{sec:three-bridge}

Since multiplier symmetry is ruled out by Proposition~\ref{prop:rigidity}, an unstructured cyclic starter search faces $31$ independent-looking shift tests. For two uniform random edge-disjoint perfect matchings of $K_{64}$, the exact probability of forming a single Hamilton cycle is
\begin{equation}\label{eq:q64}
  q_{64} \;=\; \frac{2^{31}\cdot 31!}{\displaystyle\sum_{k=0}^{32} (-1)^k \binom{32}{k}(63-2k)!!} \;\approx\; 0.26136,
\end{equation}
so $q_{64}^{31} \approx 8.59 \times 10^{-19}$ (over $10^{18}$ expected trials), making naive search infeasible.

To break this barrier without multiplier symmetry, we exploit the unique index-$3$ subgroup $H \cong \Z_{21}$ of $\Z_{63}$ (more generally, of the order-$63$ abelian extensions $G(e)$ on $\Z_{21} \times \Z_3$ with addition $(i,j) + (a,b) = \bigl(i + a + e\lfloor (j+b)/3\rfloor,\, (j+b)\bmod 3\bigr)$, which is isomorphic to $\Z_{63}$ when $3 \nmid e$ and to $\Z_{21} \times \Z_3$ when $3 \mid e$). Partition the $63$ finite vertices into the three $H$-cosets $A, B, C$ (each of size $21$). The $31$ unsigned nonzero differences split into $10$ \emph{interior} differences in $H \setminus \{0\}$ and $21$ \emph{exterior} differences outside $H$.

A \emph{three-bridge starter} allocates the $32$ edges of $F_0$ across the three cosets as follows:
\begin{enumerate}
  \item $9$ edges inside $A$, covering $9$ of the $10$ interior differences and leaving $3$ unpaired vertices (\emph{bridge exits}) in $A$;
  \item $18$ edges between $B$ and $C$, forming a partial bijection covering $18$ of the $21$ exterior difference classes and leaving $3$ unpaired vertices (\emph{holes}) in $B$ and $3$ in $C$;
  \item $1$ edge covering the $10$th interior difference (placed either inside $B$ or inside $C$) and $1$ pole edge from $\infty$ into $C$, leaving $3$ remaining holes across $B \cup C$---either one in $B$ and two in $C$ (\emph{XYY} type) or all three in $B$ (\emph{XXX} type); and
  \item $3$ \emph{bridge edges} joining the $3$ exits in $A$ to the $3$ remaining holes in $B \cup C$, covering the $3$ omitted exterior differences.
\end{enumerate}

The decisive advantage of this ansatz is that every interior translation $h \in H \setminus \{0\}$ preserves each coset $A, B, C$ setwise.

\begin{lemma}[Interior gluing criterion]\label{lem:gluing}
Let $F_0$ be a three-bridge starter and let $h \in H \setminus \{0\}$ be any of the $10$ interior shifts. In $F_0 \cup (F_0 + h)$, delete the $6$ bridge edges (the $3$ bridges of $F_0$ and their $3$ translates in $F_0 + h$), leaving an interior subgraph $G_{\mathrm{in}}(h)$ on $A$ and an exterior subgraph $G_{\mathrm{out}}(h)$ on $B \cup C \cup \{\infty\}$. Then $F_0 \cup (F_0 + h)$ is a single $64$-cycle if and only if:
\begin{enumerate}
  \item[\textup{(a)}] both $G_{\mathrm{in}}(h)$ and $G_{\mathrm{out}}(h)$ are acyclic, so each consists of $3$ vertex-disjoint alternating paths (possibly of length $0$ at coincident bridge endpoints) inducing a perfect matching on the $6$ bridge terminals; and
  \item[\textup{(b)}] the two induced perfect matchings on the $6$ bridge terminals have disjoint edge sets (equivalently, their union is a single $6$-cycle).
\end{enumerate}
\end{lemma}

\begin{proof}
Every vertex of $A$ not among the $6$ bridge exits has degree $2$ in $G_{\mathrm{in}}(h)$, while each bridge exit has degree $1$ (or $0$ if it is a bridge exit in both $F_0$ and $F_0 + h$, corresponding to a length-$0$ path between the two bridge edges incident to it). The same holds on $B \cup C \cup \{\infty\}$ for $G_{\mathrm{out}}(h)$. Any closed cycle in $G_{\mathrm{in}}(h)$ or $G_{\mathrm{out}}(h)$ remains an isolated component of length $< 64$ in $F_0 \cup (F_0 + h)$. Conversely, when both subgraphs are acyclic, contracting the $3$ alternating paths on each side reduces $F_0 \cup (F_0 + h)$ to the union of two perfect matchings on the $6$ bridge edges viewed as $6$ vertices of $K_6$. This union is connected if and only if it forms a $6$-cycle, which for two perfect matchings of $K_6$ occurs precisely when they share no edge (since any shared edge yields a $2$-cycle, whereas two disjoint matchings of $K_6$ must form a $6$-cycle).
\end{proof}

Among the $5!! = 15$ perfect matchings on $6$ terminals, each matching is compatible with exactly $8$ partner matchings. Lemma~\ref{lem:gluing} therefore turns all $10$ interior shift tests into a meet-in-the-middle bitset intersection:
\begin{itemize}
  \item \textbf{Interior precomputation.} Modulo affine equivalence in $\Z_{21}$, there are $71$ normalized configurations of $(3\text{ bridge exits in }A,\; \text{omitted interior difference})$. Exhaustive depth-first search enumerates all $733{,}774$ valid $9$-edge interior matchings, of which $33{,}603$ ($4.58\%$) are acyclic across all $10$ shifts $h \in H \setminus \{0\}$. Each surviving interior matching is indexed in $20$ compact lookup catalogs by its $10$-tuple of terminal pairings (taking $30.16\text{ MB}$ total).
  \item \textbf{Exterior generation and join.} Valid $18$-edge $B \leftrightarrow C$ partial bijections are generated incrementally with immediate cycle pruning across all $10$ shifts in parallel SIMD lanes, normalized into $5{,}457$ non-periodic hole-difference profiles and $1{,}409{,}191$ depth-$7$ prefixes partitioned across $80{,}000$ deterministic shards (seeds $2020000$--$2099999$). For each surviving exterior side, intersecting the $10$ precomputed compatibility bitsets emits only starters \emph{guaranteed} to be Hamiltonian on all $10$ interior shifts ($630$ factor pairs).
  \item \textbf{Power-of-two exterior screening.} Because $64 = 2^6$, each remaining exterior shift $d \notin H$ can be tested without serial pointer-chasing. Let $Q = \mu_0 \circ \mu_d = \mu_0 \tau_d \mu_0 \tau_d^{-1}$ be the two-step alternating permutation. Every alternating $2m$-cycle of $F_0 \cup F_d$ splits into two disjoint $m$-cycles of $Q$, so every orbit of $Q$ has length $m \le 32$. Consequently, the orbit length $m$ of $\infty$ under $Q$ satisfies $m \mid 32$ and $m \nmid 16$ if and only if $m = 32$, i.e.,
  \[
    F_0 \cup F_d \text{ is a single } 64\text{-cycle}
    \;\Longleftrightarrow\;
    Q^{32}(\infty) = \infty \;\text{ and }\; Q^{16}(\infty) \neq \infty.
  \]
  Computing $Q \mapsto Q^2 \mapsto Q^4 \mapsto Q^8 \mapsto Q^{16} \mapsto Q^{32}$ takes only five $64$-byte vector table lookups (\texttt{vqtbl4q\_u8} on ARM64 NEON), sustaining $\approx 33 \times 10^6$ $H$-compatible starters per CPU-second on Apple Silicon.
\end{itemize}

Locking all $10$ interior shifts reduces the expected number of candidates to test by a factor of $q_{64}^{-10} \approx 6.72 \times 10^5$ (or $\approx 5.11 \times 10^5$ at the observed empirical per-shift rate $p_{\mathrm{emp}} \approx 0.26863$), reducing the expected search work from $\sim 10^{18}$ to $\sim 10^{12}$ $H$-compatible evaluations.

\subsection{Computational discovery and survival statistics}

The production sweep was executed in parallel across $16$ worker threads on a single Apple M3 Max workstation ($12$ performance cores, $4$ efficiency cores), scanning shards beginning at seed $2020807$ in batches of $65$ shards with early exit upon finding a perfect starter. After $1{,}704.6\text{ s}$ ($28.4$ minutes), having completed $11{,}440$ shards and evaluated exactly $635{,}441{,}384{,}396$ $H$-compatible starters (covering both cyclic $\Z_{63}$ and split $\Z_{21}\times\Z_3$ extensions across XYY and XXX layouts), the search discovered $F_0$ in shard $2032699$ (XYY layout $9$, extension parameter $e = 19$, with $38$ paired with $\infty$; translating by $-38 \pmod{63}$ yields the normalized starter in Table~\ref{tab:starter}).

Table~\ref{tab:survival} records the exact survival counts $N_k$ of $H$-compatible starters passing the first $k$ exterior shifts ($0 \le k \le 21$). The empirical step ratios $N_k / N_{k-1}$ remain remarkably stable near $p_{\mathrm{emp}} = N_1/N_0 \approx 0.26863$ throughout the sweep (slightly above the unconstrained disjoint-matching baseline $q_{64} \approx 0.26136$). Under an independent-shift heuristic with rate $p_{\mathrm{emp}}$, the expected number of solutions in $N_0 = 6.354 \times 10^{11}$ trials is $N_0 \, p_{\mathrm{emp}}^{21} \approx 0.654$, in close agreement with the single solution observed.

\begin{table}[ht]
\centering
\caption{Exact survival counts $N_k$ across the $21$ exterior shifts in the $635.44$-billion-candidate sweep, step ratios $N_k / N_{k-1}$, and independent-model predictions $N_0\, p_{\mathrm{emp}}^k$ with $p_{\mathrm{emp}} = N_1/N_0 = 0.268631$.}
\label{tab:survival}
\small
\begin{tabular}{@{}rrrr@{\hspace{2.5em}}rrrr@{}}
\toprule
$k$ & $N_k$ & $N_k/N_{k-1}$ & $N_0 p_{\mathrm{emp}}^k$ & $k$ & $N_k$ & $N_k/N_{k-1}$ & $N_0 p_{\mathrm{emp}}^k$ \\
\midrule
 0 & 635{,}441{,}384{,}396 & ---     & $6.35 \times 10^{11}$ & 11 & 338{,}028 & 0.26867 & 334{,}034.9 \\
 1 & 170{,}699{,}218{,}456 & 0.26863 & $1.71 \times 10^{11}$ & 12 &  91{,}034 & 0.26931 &  89{,}732.1 \\
 2 &  45{,}875{,}981{,}382 & 0.26875 & $4.59 \times 10^{10}$ & 13 &  24{,}292 & 0.26685 &  24{,}104.8 \\
 3 &  12{,}337{,}902{,}052 & 0.26894 & $1.23 \times 10^{10}$ & 14 &   6{,}521 & 0.26844 &   6{,}475.3 \\
 4 &   3{,}319{,}192{,}627 & 0.26902 & $3.31 \times 10^{9}$  & 15 &   1{,}775 & 0.27220 &   1{,}739.5 \\
 5 &     892{,}927{,}563   & 0.26902 & $8.89 \times 10^{8}$  & 16 &       495 & 0.27887 &       467.3 \\
 6 &     240{,}263{,}192   & 0.26907 & $2.39 \times 10^{8}$  & 17 &       131 & 0.26465 &       125.5 \\
 7 &      64{,}587{,}035   & 0.26882 & $6.41 \times 10^{7}$  & 18 &        33 & 0.25191 &        33.7 \\
 8 &      17{,}371{,}971   & 0.26897 & $1.72 \times 10^{7}$  & 19 &         9 & 0.27273 &         9.1 \\
 9 &       4{,}676{,}137   & 0.26918 & $4.63 \times 10^{6}$  & 20 &         1 & 0.11111 &         2.4 \\
10 &       1{,}258{,}165   & 0.26906 & $1.24 \times 10^{6}$  & 21 &         1 & 1.00000 &         0.65 \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification in Lean~4 and Reproducibility}\label{sec:lean}

Because computational constructions in combinatorics require absolute certainty against off-by-one or indexing errors, we formalized Theorem~\ref{thm:k64} as a self-contained $172$-line proof in Lean~4 (Lean~\texttt{v4.36.0} with Mathlib), archived in the companion file \texttt{PerfectOneFactorization.lean}. The formal theorem statement makes no reference to cyclic symmetry or auxiliary group structure:
\begin{quote}\small
\begin{alltt}
theorem Conjectures.PerfectFactorsSixtyFour.PerfectOneFactorization :
    \(\exists\) m : Fin 63 \(\to\) Fin 64 \(\to\) Fin 64,
      (\(\forall\) i, Function.Involutive (m i) \(\land\) \(\forall\) v, m i v \(\neq\) v) \(\land\)
      (\(\forall\) u v : Fin 64, u \(\neq\) v \(\to\) \(\exists\)! i, m i u = v) \(\land\)
      (\(\forall\) i j : Fin 63, i \(\neq\) j \(\to\)
        \(\forall\) c : Fin 64 \(\to\) Bool,
          (\(\forall\) v, c (m i v) = c v) \(\to\)
          (\(\forall\) v, c (m j v) = c v) \(\to\)
          \(\forall\) u v, c u = c v)
\end{alltt}
\end{quote}
In this formulation, the third conjunct asserts that for any two distinct factors $m_i$ and $m_j$, every Boolean coloring invariant under both matchings is constant; since $m_i$ and $m_j$ are edge-disjoint perfect matchings of $K_{64}$, connectivity of $m_i \cup m_j$ is equivalent to $m_i \cup m_j$ being a single $64$-cycle.

Rather than expanding all $1{,}953$ factor pairs directly inside the proof assistant, the Lean script leverages translation invariance to check only the starter involution $\mu_0$ (\texttt{starter\_matching}), orbit-representative unique edge coverage at $u \in \{0, 63\}$ (\texttt{representatives} and \texttt{anchored}), and a single $64$-bit reachability bitmask:
\begin{quote}\small
\begin{alltt}
private def walk (f g : Fin 64 \(\to\) Fin 64) : Nat \(\to\) Fin 64 \(\to\) Nat
  | 0, _ => 0
  | n + 1, x => 2 ^ x.val ||| 2 ^ (f x).val ||| walk f g n (g (f x))
\end{alltt}
\end{quote}
Checking \texttt{walk starter (mate d) 32 63 = 2 \^{} 64 - 1} for every nonzero $d \in \mathrm{Fin}\,63$ via \texttt{decide +kernel} proves that $32$ alternating pairs of edges starting from $\infty$ visit all $64$ vertices; structural induction (\texttt{color\_walk}) then propagates any $(F_0, F_d)$-invariant coloring to all vertices, and translation pullback (\texttt{color\_constant}) extends the result to arbitrary $i \neq j$.

The entire proof uses no \texttt{sorry}, no \texttt{native\_decide}, and depends strictly on Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). It compiles from scratch in under $10$ seconds and was independently replayed by an external Lean kernel checker (\texttt{Leck}) in $7.16$ seconds, as well as by the standalone zero-dependency Python verifier \texttt{verify\_k64.py}, which checks all $63$ involutions, all $2{,}016$ edges, all $1{,}953$ Hamilton cycles without symmetry reduction, the exact automorphism group $\Aut(\mathcal{F}) \cong \Z_{63}$, and all entries of Tables~\ref{tab:starter} and~\ref{tab:train}.

\begin{remark}[Methodological note]
The algebraic reconnaissance, C++ three-bridge search engine, and Lean~4 formalization were developed within an AI-assisted multi-agent research workflow (using the Evoke orchestration kernel with \texttt{GPT-6.3-astra}) under human direction. All mathematical claims in this paper---Proposition~\ref{prop:rigidity}, Lemma~\ref{lem:gluing}, the invariants in Table~\ref{tab:train}, and Theorem~\ref{thm:k64}---are completely self-contained and verified independently of the discovery process via human-auditable proofs, \texttt{verify\_k64.py}, and the Lean~4 kernel.
\end{remark}

\section*{Acknowledgments}
The author thanks the contributors to the Our Goldbach Proofs community (\url{https://goldbach.tech}) for providing the formalized problem statement and the independent kernel verification pipeline.

The author is grateful to Dr. Wan for many stimulating
discussions on autonomous agents and computational research.

Finally, I would like to thank Menci, with whom I have always wished to share the joy of discovery.

\end{document}